\documentclass[11pt]{amsart}
\usepackage{amssymb,amsmath,amsthm}
\usepackage[margin=1.05in]{geometry}
\usepackage{booktabs}
\usepackage[hidelinks]{hyperref}

\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{computation}[theorem]{Computation}
\theoremstyle{definition}

\newtheorem{question}[theorem]{Question}
\theoremstyle{remark}

\newcommand{\FQ}{\mathrm{FQ}}
\newcommand{\F}{\mathbb{F}}
\newcommand{\gc}{\gamma_{\mathrm c}}
\newcommand{\file}[1]{\texttt{#1}}

\title[Minimum connected dominating sets in $Q_{18}$ and $Q_{34}$]{Minimum connected dominating sets and circuit codes of spread three in the hypercubes $Q_{18}$ and $Q_{34}$}
\author{Ryosuke Morita}
\address{Independent Researcher}
\email{rmorita.personal@gmail.com}
\urladdr{ORCID: \href{https://orcid.org/0009-0004-1984-8981}{0009-0004-1984-8981}}
\date{January 4, 2027}

\hypersetup{pdftitle={Minimum connected dominating sets and circuit codes of spread three in the hypercubes Q18 and Q34},pdfauthor={Ryosuke Morita}}

\begin{document}

\begin{abstract}
We show that the connected domination number of the $D$-dimensional hypercube $Q_D$ is $2^{14}=16384$ for $D=18$ and $2^{29}=536870912$ for $D=34$.
Both values are equal to $2^D/(D-2)$, which is the least size that a counting argument allows. The sets that we construct are induced cycles of spread three. So they are also
circuit codes of the largest possible length, and $K(18,3)=2^{14}$, $K(34,3)=2^{29}$. Equality in both cases was known before for $D=6$ and, by recent work of Lyle, for $D=10$. We describe two reductions of
the problem in $Q_{2n+2}$ to one about four colourings of $Q_n$, and a theorem that produces such colourings of $Q_{2n}$ from colourings of $Q_n$. Both cycles come from one table of
$768$ digits, which is printed here; the finite checks that remain concern $Q_8$ and $Q_{16}$ and take seconds. The cycle in $Q_{34}$ was also checked directly, at all $2^{34}$ vertices. We do not know
whether equality holds for all $D=2^k+2$; the next case is $D=66$.
\end{abstract}

\maketitle

\section{Introduction}

The hypercube $Q_D$ is the graph on $\F_2^D$ in which two vertices are adjacent if they differ in one coordinate. A set $S$ of vertices is a \emph{connected dominating set} if it
induces a connected subgraph and every vertex is in $S$ or has a neighbour in $S$. The least size of such a set is the connected domination number $\gc(Q_D)$.

A \emph{circuit code of spread three} in $Q_D$ is an induced cycle $S$ such that two points of $S$ whose distance along the cycle is at least three have distance at least three in $Q_D$. The greatest length of
such a cycle is denoted by $K(D,3)$.

These two numbers are bounded from opposite sides by nearly the same expression:
\begin{equation}\label{eq:bounds}
  \gc(Q_D)\ \ge\ \frac{2^D-4}{D-2},\qquad K(D,3)\ \le\ \frac{2^D}{D-2}\qquad(D\ge3).
\end{equation}
Both bounds are known~\cite{bhkl,dhm,lyle2,singleton}; short proofs are in Section~\ref{sec:counting}. The number $2^D/(D-2)$ is an integer only if $D-2$ is a power of two.

\begin{theorem}\label{thm:main}
We have
\[
  \gc(Q_{18})=K(18,3)=2^{14}=16384,\qquad \gc(Q_{34})=K(34,3)=2^{29}=536870912 .
\]
In each of the two cubes, all these values are attained by one and the same cycle.
\end{theorem}

Let $\FQ_n$ be the folded $n$-cube, which is $Q_{n-1}$ together with the edges between antipodal points, and let $a(n)=\gc(\FQ_n)$ (OEIS A404241~\cite{oeis}).

\begin{corollary}\label{cor:up}
We have $\gc(Q_n)\le2^{n-4}$ for $n\ge18$ and $\gc(Q_n)\le2^{n-5}$ for $n\ge34$. Consequently $a(n)\le2^{n-5}$ for $n\ge19$ and $a(n)\le2^{n-6}$ for $n\ge35$.
\end{corollary}
\begin{proof}
If $S$ is a connected dominating set of $Q_n$, then $S\times\{0,1\}$ is one of $Q_{n+1}$. Since $\FQ_n$ contains $Q_{n-1}$ as a spanning subgraph, $a(n)\le\gc(Q_{n-1})$.
\end{proof}

Theorem~1.1 of Caha and Koubek~\cite{ck} implies $\gc(Q_n)\le2^{n-k}$ for $n\ge2^k+2k-2$, because the path of their tree is a connected dominating set. So the first bound is known for $n\ge22$ and the second for $n\ge40$. What the corollary adds are the
dimensions $18\le n\le21$ and $34\le n\le39$ for the cube, and $19\le n\le22$ and $35\le n\le40$ for the folded cube.

\subsection*{What is known, and what we add}
For $D=6$ the value $2^D/(D-2)=16$ is attained by both numbers~\cite{bhkl,dhm}. For $D=10$ Lyle~\cite{lyle1} recently found a dominating cycle with $128$ vertices, so both numbers are $128$. (For $D=4$ we have $K(4,3)=8=2^D/(D-2)$, but $\gc(Q_4)=6$.) For $D=18$ the longest circuit code of spread three that we found in the
literature has length $15824$ and is also due to Lyle~\cite{lyle2}; before that, $5212$ was the record in a table by Byrnes~\cite{byrnes}. The published upper bounds for the connected domination number that we know
give $20478$ for $Q_{18}$ and $671088638$ for $Q_{34}$ (Griggs~\cite[Proposition~5.1 of the arXiv version]{griggs}). It is also known that $\gc(Q_D)$ and the length of the shortest dominating cycle are asymptotically $2^D/D$~\cite{bhkl,griggs}.

The arrangement of four codes in Section~\ref{sec:four} and the idea of changing parts of the codes in order to join cycles are Lyle's~\cite{lyle2}. Doubling the length of perfect codes by combining
partitions is due to Solov'eva~\cite{soloveva} and Phelps~\cite{phelps}, and replacing a part of a perfect code by another set that covers the same vertices is a standard technique~\cite{ev}. Behague~\cite{behague} decomposes cubes
into perfect matchings such that many unions of two of them are Hamiltonian cycles, and joins the cycles in parallel subcubes in a way similar to our proofs.
Gregor~\cite{gregor} constructs decompositions of $Q_n$ into perfect matchings from extended Hamming codes, for $n$ a power of two. We had access only to the abstract of that paper. Perfect matchings that arise from codes, as in Section~\ref{sec:colourings},
may therefore already occur there; the abstract does not mention Hamiltonian cycles or domination. The papers \cite{ev,phelps,singleton,soloveva} are cited from later descriptions of their results; we have not read them in full.

We have not found the values in Theorem~\ref{thm:main}, the bounds of Corollary~\ref{cor:up} in the dimensions named above, nor the values in Corollary~\ref{cor:cat}, nor Lemma~\ref{lem:last}, Theorem~\ref{thm:double} and Proposition~\ref{prop:F} in this form, in the literature. We searched the OEIS, Zenodo, Lyle's repositories, zbMATH, Crossref, arXiv and the web on January 3 and 4, 2027. Such a
search cannot rule out an earlier source.

\subsection*{How far the result depends on computers}
The lemmas and theorems are proved by hand. What is left to a computer is stated as Computations~\ref{comp:seed} and~\ref{comp:A}: whether the printed colourings of $Q_8$ are perfect, and whether certain permutations of at most $2^{15}$ points are single cycles. The same is checked for the small examples with $n=4$. A short program does all this in a few seconds. A second program checks the cycles in $Q_{18}$ and $Q_{34}$ from the definition and uses none of our lemmas (Section~\ref{sec:direct}). Nothing has been verified in a proof assistant.

\section{The two bounds}\label{sec:counting}

Two vertices of $Q_D$ at distance two have exactly two common neighbours.

\begin{proof}[Proof of~\eqref{eq:bounds}]
Let $S$ be a connected dominating set with $k$ vertices. Since $D\ge3$, we have $k\ge2$. Order $S$ so that every vertex after the first is adjacent to an earlier one. The first two vertices dominate $2D$ vertices, themselves included. Let $v$ be a later
vertex, $p$ an earlier neighbour of $v$, and $q$ an earlier neighbour of $p$, which exists because the earlier vertices induce a connected graph with at least two vertices. Then $v$ and $p$ are already dominated, and so is the
second common neighbour of $v$ and $q$. So $v$ dominates at most $D+1-3=D-2$ new vertices. Hence $2^D\le2D+(k-2)(D-2)=(D-2)k+4$.

Let $S$ be a circuit code of spread three with $L$ vertices, and let $f(x)$ be the number of neighbours of $x$ in $S$. Two points of $S$ at distance two in $Q_D$ have distance two on the cycle, so there are at most $L$ such pairs. Each of them has two common
neighbours, so $\sum_x\binom{f(x)}2\le2L$. As $f\le1+\binom f2$, we get $DL=\sum_xf(x)\le2^D+2L$.
\end{proof}

If $D=2^k+2$ with $k\ge3$, then $4/(D-2)<1$, and~\eqref{eq:bounds} gives $\gc(Q_D)\ge2^D/(D-2)=2^{D-k}$. So for Theorem~\ref{thm:main} we need a dominating cycle of length $2^D/(D-2)$ and spread three, for $D=18$ and $D=34$. (For $k=2$ the bound~\eqref{eq:bounds} gives only
$15$. The value $16$ follows from a sharper bound in~\cite[Theorem~1(ii)]{dhm}.)

\section{Four codes}\label{sec:four}

Let $N\ge4$ be a power of two. The \emph{parity} of a vertex is the parity of the number of its ones. We say that a set $X$ of vertices of $Q_N$ of parity $p$ is a \emph{code} of parity $p$ if every vertex of parity $p+1$ has exactly one neighbour in $X$. Counting edges gives $|X|=2^{N-1}/N$. (These are
the extended perfect codes of length $N$.) If $X$ and $Y$ are codes of different parity, every point of $X$ has exactly one neighbour in $Y$, and this defines a bijection $X\to Y$.

Let $X_0,X_1,X_2,X_3$ be codes of $Q_N$, where $X_i$ has parity $i$ mod~$2$. Indices are read modulo~$4$. Denote by
\[
  F\colon X_0\to X_1\to X_2\to X_3\to X_0
\]
the composition of the four bijections. We say that the four codes are \emph{single} if the permutation $F$ of $X_0$ is one cycle of length $|X_0|$.

Let $g_0,g_1,g_2,g_3=00,01,11,10$ be the vertices of $Q_2$ in cyclic order, and put
\[
  S=\bigcup_{i=0}^3\,(X_i\cup X_{i+1})\times\{g_i\}\ \subset\ Q_N\times Q_2=Q_{N+2}.
\]
We call $Q_N\times\{g_i\}$ the \emph{layer} $i$.

\begin{proposition}\label{prop:four}
If the four codes are single, then $S$ is an induced cycle of length $2^{N+2}/N$. It dominates $Q_{N+2}$ and has spread three.
\end{proposition}
\begin{proof}
First, $X_0\cap X_2=\emptyset$. Indeed, for $x\in X_0\cap X_2$ the map $F$ goes from $x$ to a neighbour $y\in X_1$, then back to $x$, the only neighbour of $y$ in $X_2$, then to some $z\in X_3$, and back to $x$. So $x$ is a fixed point of $F$, which is impossible as
$|X_0|\ge2$. Similarly, for $x\in X_1\cap X_3$ the neighbour of $x$ in $X_0$ would be a fixed point. Hence $X_1\cap X_3=\emptyset$.

Let $f(x,i)$ be the number of neighbours of the vertex $(x,g_i)$ in $S$. Inside layer $i$ there is exactly one, because one of $X_i,X_{i+1}$ is a code of the parity opposite to that of $x$. In the layers $i-1$ and $i+1$ the only candidate is $x$ itself, and
\begin{equation}\label{eq:f}
  f(x,i)=1+[x\in X_{i-1}\cup X_i]+[x\in X_{i+1}\cup X_{i+2}].
\end{equation}
The index sets for the parity of $x$ are $\{i,i+2\}$ or $\{i-1,i+1\}$. So at most one of the brackets in~\eqref{eq:f} is $1$, because $X_i\cap X_{i+2}=\emptyset$ for all $i$. Thus $f\in\{1,2\}$ everywhere, and $S$ dominates. If $x\in X_i\cup X_{i+1}$, one bracket is $1$, so $S$ induces a $2$-regular graph.

Let $x_0\in X_0$, and let $x_1\in X_1$, $x_2\in X_2$, $x_3\in X_3$, $x_0'=F(x_0)$ be the points that follow. In the graph induced by $S$ the point $(x_0,g_0)$ is followed by
\[
  (x_1,g_0),\ (x_1,g_1),\ (x_2,g_1),\ (x_2,g_2),\ (x_3,g_2),\ (x_3,g_3),\ (x_0',g_3),\ (x_0',g_0).
\]
As $F$ is one cycle, this walk passes through all points of $S$, and $S$ is one cycle of length $L=8|X_0|=2^{N+2}/N$.

Finally, let $P$ be the number of pairs of points of $S$ at distance two in $Q_{N+2}$. Since $f\in\{1,2\}$,
\[
  2P=\sum\tbinom f2=\sum(f-1)=(N+2)L-2^{N+2}=2L .
\]
So $P=L$. The $L$ pairs of points with distance two on the cycle are such pairs, hence there are no others. No two points of $S$ are adjacent except neighbours on the cycle, so $S$ has spread three.
\end{proof}

We do not claim that the last part is new: Blass et al.~\cite{bhkl} treat dominating cycles of length $2^D/(D-2)$ and their relation to circuit codes of spread three. We include the short argument for completeness.

\section{Perfect colourings}\label{sec:colourings}

Let $n\ge4$ be a power of two. A map $c$ from $\F_2^n$ to a set of $n$ colours is a \emph{perfect colouring} of $Q_n$ if the $n$ neighbours of each vertex have $n$ different colours. Then the vertices of a given colour and a given parity form a code. We also use colourings that are
defined only on the vertices of one parity, with the same condition at the vertices of the other parity.

Let $c_0,c_1,c_2,c_3$ be perfect colourings of $Q_n$ with the same set of colours. For $i$ modulo $4$ and $s\in\{0,1\}$ let
\[
  \phi_i^s\colon\{x:\text{ parity }i+s\}\to\{y:\text{ parity }i+1+s\}
\]
be the map that sends $x$ to its neighbour $y$ with $c_{i+1}(y)=c_i(x)$. It is a bijection; the inverse sends $y$ to its neighbour $x$ with $c_i(x)=c_{i+1}(y)$. We call $s$ the \emph{sheet}. On the sheet $s=0$ only the values of $c_i$ at the vertices of parity $i$ occur.

For a colour $j$ let $X_i$ be the code $\{x:\ c_i(x)=j,\ x\text{ has parity }i\}$. The composition $\phi_3^0\phi_2^0\phi_1^0\phi_0^0$ maps $X_0$ to itself, and its restriction to $X_0$ is the map $F$ of Section~\ref{sec:four}. Maps are composed from right to left. We use two conditions.
\begin{enumerate}
\item[(A)] The permutation $\phi_1^0\phi_0^0$ of the even vertices of $Q_n$ is one cycle.
\item[(B)] For each colour $j$, the four codes $\{x:\ c_i(x)=j,\ x\text{ has parity }i\}$, $i=0,\dots,3$, are single.
\end{enumerate}

\begin{lemma}\label{lem:last}
Suppose that there are perfect colourings $c_0,\dots,c_3$ of $Q_n$ with {\rm(A)} and {\rm(B)}. Then there are four single codes in $Q_{2n}$, and $Q_{2n+2}$ contains an induced dominating cycle of length $2^{2n+2}/(2n)$ and spread three.
\end{lemma}
\begin{proof}
Write the vertices of $Q_{2n}$ as $(u,a)$ with $u,a\in\F_2^n$, and let $\kappa\in\F_2^n$ be odd. Put
\[
  X_i=\{(u,a):\ a\text{ even},\ u\text{ of parity }i,\ c_i(u)=c_1(a+\kappa)\}.
\]
\emph{These are codes.} Let $(u,b)$ have parity $i+1$. If $b$ is even, $u$ has parity $i+1$, and the neighbours in $X_i$ are the points $(u',b)$ with $u'$ adjacent to $u$ and $c_i(u')=c_1(b+\kappa)$; there is one. If $b$ is odd, the neighbours in $X_i$ are the points
$(u,b')$ with $b'$ adjacent to $b$ and $c_1(b'+\kappa)=c_i(u)$. As $b'+\kappa$ runs through the neighbours of $b+\kappa$, there is one.

\emph{An exchange in $X_1$.} For even $a$ let $p_a=(a+\kappa,a)$ and $p_a'=(a,a+\kappa)$. Then $p_a\in X_1$ and $p'_a\notin X_1$. Let $X_1'$ arise from $X_1$ by replacing all $p_a$ by the $p_a'$. Let $(u,b)$ be an even vertex. If $b$ is even, its only possible neighbour among the $p_a$ is $p_b$; if $b$ is odd, $u$
is odd, and the only possible one is $p_{u+\kappa}$. In both cases it is a neighbour if and only if $u+b+\kappa$ has exactly one $1$. By symmetry the same holds for the $p_a'$. So $X_1'$ is a code.

\emph{The codes $X_0,X_1',X_2,X_3$ are single.} Before the exchange, the maps between the codes keep $a$, because all points have even second coordinate. So by (B) the points with a fixed $a$ form one cycle, the one of the colour $j=c_1(a+\kappa)$. This cycle contains exactly one of the points that are replaced, namely $p_a$. Let
$(u_a,a)\in X_0$ and $(w_a,a)\in X_2$ be the points before and after $p_a$. Then
\[
  \phi_0^0(u_a)=a+\kappa,\qquad \phi_1^0(a+\kappa)=w_a .
\]
After the exchange, the neighbour of $(u_a,a)$ in $X_1'$ is $(u_a,u_a+\kappa)=p'_{u_a}$, because $u_a+\kappa$ is adjacent to $a$. The neighbour of $p'_{u_a}$ in $X_2$ has an even second coordinate, so it is $(u_a,b)$ with $b$ adjacent to $u_a+\kappa$ and $c_2(u_a)=c_1(b+\kappa)$. This means
$\phi_1^0(b+\kappa)=u_a$, that is, $u_a=w_b$. So the path that remains of the cycle of $a$, from $(w_a,a)$ to $(u_a,a)$, is now followed by the path of $b$, where
\[
  \phi_1^0(b+\kappa)=u_a=(\phi_0^0)^{-1}(a+\kappa),\qquad\text{so}\qquad \phi_0^0\phi_1^0(b+\kappa)=a+\kappa .
\]
The permutation $\phi_0^0\phi_1^0$ of the odd vertices is conjugate to $\phi_1^0\phi_0^0$, which is one cycle by (A). Hence the paths of all even $a$ are joined to one cycle.

The second claim follows from Proposition~\ref{prop:four} with $N=2n$.
\end{proof}

For $n=4$ suitable colourings are easily found at random. The following ones give a cycle of length $128$ in $Q_{10}$, as in~\cite{lyle1}. The strings list the colours of the vertices $0,1,\dots,15$, where the coordinate $x_i$ is the $i$-th binary digit, beginning with $i=0$ for the last digit:
\[\texttt{3231120000211323},\quad \texttt{2231130000311322},\quad \texttt{1020132332310201},\quad \texttt{3012310220132103}.\]

\section{Doubling}\label{sec:double}

Let $e_0,\dots,e_{n-1}$ be the standard basis of $\F_2^n$. By an \emph{isometry} we mean an automorphism of $Q_n$, that is, a permutation of the coordinates followed by a translation. It is \emph{even} if it preserves the parity.

\begin{theorem}\label{thm:double}
Let $c_0,c_1,c_2,c_3$ be perfect colourings of $Q_n$, and let $\gamma$ be an even isometry such that $c_2=c_0\circ\gamma$. Suppose that for both $s=0$ and $s=1$
\begin{enumerate}
\item[(i)] for each colour $j$ the permutation $\phi_3^s\phi_2^s\phi_1^s\phi_0^s$ is one cycle on the vertices $x$ of parity $s$ with $c_0(x)=j$;
\item[(ii)] the permutations $\phi_0^s\phi_3^s$ and $\phi_2^s\phi_1^s$ of the vertices of parity $s+1$ are one cycle each.
\end{enumerate}
Then for each subset $A$ of $\{0,\dots,n-1\}$ there are colourings $C_0,\dots,C_3$ of $Q_{2n}$, described in the proof, that satisfy {\rm(B)}; here $C_i$ is a perfect colouring of the vertices of parity $i$.
\end{theorem}

Condition (A) is not claimed. For a given $A$ it has to be checked.

\begin{proof}
The colours of $Q_{2n}$ are the pairs $(k,\varepsilon)$ with $0\le k<n$ and $\varepsilon\in\F_2$. Write $|v|$ for the parity of $v$. For $v\in\F_2^n$ the vertices $v+e_0+e_k$ are the neighbours of $v+e_0$, so $r_v(k)=c_0(v+e_0+e_k)$ is a bijection from $\{0,\dots,n-1\}$ to the colours of $Q_n$. For a vertex
$(w,v)$ of parity $i$ let
\[
  C_i(w,v)=(k,|v|),\qquad\text{where }c_i(w)=r_v(k).
\]

\emph{This is perfect.} Let $(w,v)$ have parity $i+1$. Its neighbours $(w',v)$ have the colours $(k,|v|)$, and each $k$ occurs once since the $c_i(w')$ are different. Its neighbours $(w,v')$ have second component $|v|+1$. For a given $k$, the vertices $v'+e_0+e_k$ run through the neighbours of
$v+e_0+e_k$, so exactly one $v'$ has $c_0(v'+e_0+e_k)=c_i(w)$. So each $k$ occurs once.

\emph{The exchanges.} For $k\in A$ let $\alpha_k(v)=v+e_0+e_k$, and for $k\notin A$ let $\alpha_k(v)=\gamma^{-1}(v+e_0+e_k)$. These are even isometries. The vertices $(\alpha_k(v),v)$ are even. For $k\in A$ their colour under $C_0$ has first component $k$. For $k\notin A$ their colour under $C_2$ has
first component $k$, as $c_2(\alpha_k(v))=c_0(v+e_0+e_k)$. Now change the second component of $C_0$ at all $(\alpha_k(v),v)$ with $k\in A$, and the second component of $C_2$ at all $(\alpha_k(v),v)$ with $k\notin A$.

The colourings stay perfect. Indeed, fix $k$ and let $(w,v)$ be an odd vertex. It is adjacent to $(\alpha_k(v),v)$ if and only if $w$ is adjacent to $\alpha_k(v)$, and to $(w,\alpha_k^{-1}(w))$ if and only if $v$ is adjacent to $\alpha_k^{-1}(w)$. These conditions are equivalent, and there are no other neighbours of the form $(\alpha_k(v'),v')$. So either
none or two neighbours of $(w,v)$ are changed for this $k$. In the second case their colours before the change are $(k,|v|)$ and $(k,|v|+1)$, and the change interchanges them.

\emph{Condition} (B). Fix a colour $(k,\varepsilon)$. We have to follow the four codes of this colour. Before the exchange, all points $(w,v)$ of this colour have $|v|=\varepsilon$. So the steps from one code to the next keep $v$, and on the points with a fixed $v$ they are the maps $\phi_i^\varepsilon$ on the colour $r_v(k)$. By (i) there is one cycle
for each $v$ with $|v|=\varepsilon$.

Let $k\in A$, and write $\alpha=\alpha_k$. Of the four codes only that of $C_0$ changes: for $|v|=\varepsilon$ it loses the point $(\alpha(v),v)$, and for $|v'|=\varepsilon+1$ it gains $(\alpha(v'),v')$. So the cycle of each $v$ is cut at one place. Let $(p_v,v)$ and $(q_v,v)$ be the points of the
fourth and the second code before and after $(\alpha(v),v)$, so that
\[
  \phi_3^\varepsilon(p_v)=\alpha(v),\qquad \phi_0^\varepsilon(\alpha(v))=q_v .
\]
After the exchange, the neighbour of $(p_v,v)$ in the first code is $(p_v,v')$ with $v'=\alpha^{-1}(p_v)$. This point is new and adjacent to $(p_v,v)$, as $p_v$ is adjacent to $\alpha(v)$. Its neighbour in the second code has the form $(p_v,v'')$ with $|v''|=\varepsilon$, as the second components in that code are
unchanged. By the definition of $C_1$ we have $c_1(p_v)=r_{v''}(k)=c_0(\alpha(v''))$. Here $p_v=\alpha(v')$ is adjacent to $\alpha(v'')$, so $\phi_0^\varepsilon(\alpha(v''))=p_v$, that is, $p_v=q_{v''}$. So the path that remains of the cycle of $v$ is followed by the path of $v''$, where
\[
  \phi_3^\varepsilon\phi_0^\varepsilon(\alpha(v''))=\alpha(v).
\]
The permutation $\phi_3^\varepsilon\phi_0^\varepsilon$ of the vertices of parity $\varepsilon$ is conjugate to $\phi_0^\varepsilon\phi_3^\varepsilon$, which is one cycle by (ii). As $\alpha$ is a bijection of the vertices of parity $\varepsilon$, all paths are joined to one cycle.

For $k\notin A$ only the code of $C_2$ changes. The same argument applies with all indices increased by two: $(p_v,v)$ and $(q_v,v)$ are now the points of the second and the fourth code with $\phi_1^\varepsilon(p_v)=\alpha(v)$ and $\phi_2^\varepsilon(\alpha(v))=q_v$, the equation for $v''$ is
$c_3(p_v)=r_{v''}(k)=c_2(\alpha(v''))$, and one uses that $\phi_1^\varepsilon\phi_2^\varepsilon$ is conjugate to $\phi_2^\varepsilon\phi_1^\varepsilon$.
\end{proof}

\section{Proof of Theorem~\ref{thm:main}}\label{sec:proof}

Identify the vertex $x\in\F_2^8$ with the number $\sum_ix_i2^i$. The appendix lists three colourings $c_0,c_1,c_3$ of $Q_8$ with the colours $0,\dots,7$. Let $\gamma$ be the isometry of $Q_8$ that maps
\[
  e_0,e_1,e_2,e_3,e_4,e_5,e_6,e_7\quad\text{to}\quad e_1,e_0,e_3,e_2,e_5,e_6,e_7,e_4
\]
and then adds $e_2+e_4$. It is even. Put $c_2=c_0\circ\gamma$.

\begin{computation}\label{comp:seed}
The colourings $c_0,c_1,c_2,c_3$ are perfect, they satisfy the conditions {\rm(i)} and {\rm(ii)} of Theorem~\ref{thm:double}, and they satisfy {\rm(A)}.
\end{computation}

Condition (i) for $s=0$ is (B). So Lemma~\ref{lem:last} with $n=8$ gives an induced dominating cycle of length $2^{18}/16=2^{14}$ and spread three in $Q_{18}$.

\begin{computation}\label{comp:A}
For $A=\{4,5,6\}$ the colourings $C_0,\dots,C_3$ of $Q_{16}$ from Theorem~\ref{thm:double} satisfy {\rm(A)}: the permutation in {\rm(A)} is one cycle of length $2^{15}$.
\end{computation}

By Theorem~\ref{thm:double} they satisfy (B) as well. The program \file{verify.py} also checks (B) for these colourings directly, so the result for $Q_{34}$ does not depend on the proof of Theorem~\ref{thm:double}. So Lemma~\ref{lem:last} with $n=16$ gives an induced dominating cycle of length $2^{34}/32=2^{29}$ and spread three in $Q_{34}$. (Lemma~\ref{lem:last} uses the colouring with index $i$ only at the vertices of parity $i$.) Together with~\eqref{eq:bounds} this proves Theorem~\ref{thm:main}.
\qed

\subsection*{A direct check}\label{sec:direct}
The program \file{check\_cycle.cpp} builds the set $S\subset Q_{34}$ of Lemma~\ref{lem:last} and Proposition~\ref{prop:four} as a table of $2^{34}$ bits. It then uses only the definition of the cube. It counts the neighbours in $S$ of each of the $2^{34}$ vertices, and it walks along $S$, looking in each step for the next point among the $34$ neighbours. The result is as follows.
\begin{itemize}
\item $S$ has $536870912$ points, and each of them has exactly two neighbours in $S$.
\item Of the other vertices, $16106127360$ have one neighbour in $S$ and $536870912$ have two. No other number occurs.
\item The walk returns to its starting point for the first time after $536870912$ steps.
\end{itemize}
So $S$ is an induced dominating cycle. This check does not depend on Lemma~\ref{lem:last}, Theorem~\ref{thm:double} or Proposition~\ref{prop:four}. With the numbers in the second item, the count of pairs at the end of the proof of Proposition~\ref{prop:four} gives again that the spread is three. It took $36$ seconds on four processor cores and needs $2$ GB of memory. For $Q_{18}$
the same program gives the corresponding result. The program \file{verify.py} also tests the spread in $Q_{18}$ directly.

\section{Spanning caterpillars}

Caha and Koubek~\cite{ck} study trees that consist of a path with $2^m$ vertices and $2^i-1$ further leaves at each of its vertices. In the notation of~\cite{ck}, let $\gamma(i)$ be the least $m$ for which such a tree spans $Q_{m+i}$. They proved
$2^i-i+2\le\gamma(i)\le2^i+i-2$ for $i\ge2$ and left the exact value open for $i>2$~\cite[Corollary~1.2]{ck}.

\begin{corollary}\label{cor:cat}
We have $\gamma(i)=2^i-i+2$ for $i=3,4,5$, that is, $\gamma(3)=7$, $\gamma(4)=14$ and $\gamma(5)=29$.
\end{corollary}
\begin{proof}
Let $D=2^i+2$, and let $z_0,\dots,z_{L-1}$ be a dominating cycle in $Q_D$ of length $L=2^D/(D-2)=2^{D-i}$ that comes from Proposition~\ref{prop:four}. For $i=3$ we use the example after Lemma~\ref{lem:last}; Lyle's cycle~\cite{lyle1} would do as well. Each vertex outside the cycle has one or two neighbours on it. If it has two, they are at distance two,
so they are $z_j$ and $z_{j+2}$ for some $j$. Conversely, $z_j$ and $z_{j+2}$ have two common neighbours, $z_{j+1}$ and a second one $o_j$. The latter is not on the cycle, because the cycle is induced and $L>4$. The $o_j$ are different from each other, since none of them has more than two neighbours on the cycle.

Join each outside vertex with one neighbour on the cycle to this neighbour, and join $o_j$ to $z_j$. Each $z_j$ has $D-2=2^i$ neighbours outside the cycle. Exactly one of them, $o_{j-2}$, is not joined to it. So each $z_j$ gets $2^i-1$ leaves. Remove one edge of the cycle. The result is a tree of the required form
with $m=D-i=2^i-i+2$ that spans $Q_D$.
\end{proof}

If a tree of this form spans $Q_D$, then two copies of it, joined at one end of their paths, form such a tree in $Q_{D+1}$, with $m+1$ in place of $m$. So for $i=3,4,5$ such trees exist if and only if $m\ge2^i-i+2$.

\section{Condition (A) in all dimensions}\label{sec:F}

Theorem~\ref{thm:double} needs a search for $A$, and we do not know how to apply it again to its own result. Condition (A) alone is easier: it can be satisfied for every $n=2^m\ge4$. Let $c_0,c_1,c_2$ be perfect colourings of $Q_n$, and define $\phi_0^s$ and $\phi_1^s$ as before. Let $F(n)$ be the statement that there are $c_0,c_1,c_2$ for which the four permutations
\[
  \phi_1^0\phi_0^0,\qquad \phi_1^1\phi_0^1,\qquad \phi_0^1\phi_0^0,\qquad \phi_1^0\phi_1^1
\]
are one cycle each, the first, the third and the fourth on the even and the second on the odd vertices.

\begin{proposition}\label{prop:F}
$F(n)$ implies $F(2n)$. Since $F(4)$ holds, for every $n=2^m\ge4$ there are perfect colourings of $Q_n$ with {\rm(A)}.
\end{proposition}
\begin{proof}
For $F(4)$ one can take the colourings (in the notation used after Lemma~\ref{lem:last})
\[c_0=\texttt{2121030330301212},\qquad c_1=\texttt{0302131221312030},\qquad c_2=\texttt{1013302222033101}.\]

Let $c_0,c_1,c_2$ be as in $F(n)$. Let the colours be the elements of $\F_2^m$, let $\kappa\in\F_2^n$ be even and $\lambda\in\F_2^n$ odd. The colours of $Q_{2n}$ are the elements of $\F_2^m\times\F_2$. For $i=0,1,2$ and $(u,v)\in\F_2^n\times\F_2^n$ of parity $i+s$ put
\[
  C_i(u,v)=\bigl(c_i(u)+r^s(v),\,|v|\bigr),\qquad r^0(v)=c_0(v+\kappa),\quad r^1(v)=c_2(v+\lambda).
\]
All neighbours of a vertex have the same parity, and hence the same $s$. So $C_i$ is perfect: among the neighbours $(u',v)$, and also among the neighbours $(u,v')$, each first component occurs once. Now change the second component of $C_0$ at all points $(v+\kappa,v)$, which belong to $s=0$, and the second component of $C_2$ at all points $(v+\lambda,v)$, which belong to
$s=1$. At all these points the first component is $0$. As in the proof of Theorem~\ref{thm:double}, the colourings stay perfect.

Denote the maps for the $C_i$ by $\Phi_i^s$. Before the change, they keep $v$. On the points with a fixed $v$, the map $\Phi_i^s$ is $\phi_i^{s+|v|}$, because $r^s(v)$ cancels. By $F(n)$, each of the four permutations $\Phi_1^0\Phi_0^0$, $\Phi_1^1\Phi_0^1$, $\Phi_0^1\Phi_0^0$, $\Phi_1^0\Phi_1^1$ has one cycle for each $v$. (For odd $v$, two of them act as conjugates of permutations in $F(n)$.)

The change in $C_0$ affects only $\Phi_0^0$, and the change in $C_2$ affects only $\Phi_1^1$. Each of the four permutations contains exactly one of these two maps. Consider $\Phi_0^0$. It changes only at the points $y_v=(v+\kappa,v)$. Let $(z_v,v)$ be the image of $y_v$ before the change, so $z_v=\phi_0^{|v|}(v+\kappa)$. After the change the image of $y_v$ has the form
$(v+\kappa,v')$ with $v'$ adjacent to $v$ and $c_1(v+\kappa)=c_0(v'+\kappa)$. This says $v+\kappa=\phi_0^{|v'|}(v'+\kappa)=z_{v'}$. So the image of $y_v$ is now $(z_{v'},v')$, the point that followed $y_{v'}$ before. Hence the cycles of all $v$, each cut at one place, are joined in the order $v\mapsto v'$. With $x=v+\kappa$ and $x'=v'+\kappa$ we have
$x=\phi_0^{|x'|}(x')$. The map $x'\mapsto\phi_0^{|x'|}(x')$ on all vertices of $Q_n$ changes the parity, and its square is $\phi_0^1\phi_0^0$ on the even vertices, which is one cycle. So it is one cycle of length $2^n$, and all cycles are joined to one.

For $\Phi_1^1$ apply the same argument to the inverse map, which goes from $C_2$ to $C_1$. Here one uses that $\phi_1^0\phi_1^1$ is one cycle.
\end{proof}

\begin{question}
Are there, for every $n=2^m\ge4$, perfect colourings of $Q_n$ with both {\rm(A)} and {\rm(B)}?
\end{question}

If so, then $\gc(Q_D)=K(D,3)=2^D/(D-2)$ for all $D=2^k+2$ with $k\ge3$. We know the answer only for $n=4,8,16$. The first open case is $n=32$, which would settle $Q_{66}$.

\section{How the cycles were found}\label{sec:found}

Our first cycle of length $2^{14}$ in $Q_{18}$ was found without Lemma~\ref{lem:last}. We took four extended Hamming codes in $Q_{16}$ in Lyle's arrangement and chose the labelling of their coordinates by simulated annealing. This left eight cycles, which were joined by exchanging parts of the codes. This cycle is
in the file \file{q18\_first.txt}. Lemma~\ref{lem:last} and Proposition~\ref{prop:F} came next. For $n=16$ we could satisfy (A), and (B) for all but one of the $16$ colours.

The colourings that settle $Q_{34}$, and Theorem~\ref{thm:double} with its proof, were found by another AI system, Google's Antigravity with the model Gemini Neon, to which we had given the problem, the two reductions and our partial results. It searched by computer for colourings of $Q_8$ that satisfy the hypotheses of Theorem~\ref{thm:double}, and then for a set $A$ that gives~(A). The table in the appendix is its
result. That the same table also gives a cycle in $Q_{18}$ was noticed while this paper was written. The search programs are included for the record. They are not needed for the proof.

\subsection*{Data}
The programs \file{verify.py} (Computations~\ref{comp:seed} and~\ref{comp:A}, the examples for $n=4$, and the cycles in $Q_{10}$ and $Q_{18}$) and \file{check\_cycle.cpp}, the colourings and the logs are at
\begin{center}\url{https://github.com/rmorita-research/hypercube-perfect-cycles}.\end{center}

\section*{Use of AI}
The arguments, the programs, the computations and the text of this paper were produced by AI models at the request of the author. The author chose the topic and decided on the approach, and has not checked that the proofs and the programs are correct. No human has checked them.
Claude Opus~5.6, running in Claude Code, found our first cycle in $Q_{18}$, Lemma~\ref{lem:last} and Proposition~\ref{prop:F}, and wrote the programs \file{verify.py} and \file{check\_cycle.cpp} and the text. Gemini Neon, running in Google Antigravity, found Theorem~\ref{thm:double} and its proof and the colourings that give the cycle in $Q_{34}$. It also pointed out that single codes satisfy $X_0\cap X_2=X_1\cap X_3=\emptyset$, the first step in the proof of Proposition~\ref{prop:four}.
Separate sessions of Claude Opus~5.6 read the proofs line by line and checked the cycles in $Q_{18}$ and $Q_{34}$ with programs of their own; \file{check\_cycle.cpp} is a revised version of one of these. Claude Fable~5.2, running in Claude Code, did a final review. It read all proofs line by line, rebuilt the colourings of $Q_{16}$ and the cycles in $Q_{10}$ and $Q_{18}$ from the text of this paper with programs of its own, reran the direct check in $Q_{34}$ on these colourings, and tested Theorem~\ref{thm:double} on further examples.
In the search for related work Claude Sonnet~5.6 collected candidate references, which were then read and assessed by Claude Opus~5.6.

\appendix
\section{The colourings of $Q_8$}\label{sec:app}

Each block lists the colours of the vertices $0,1,\dots,255$, in rows of $64$. The colouring $c_2=c_0\circ\gamma$ is not listed; $\gamma$ is given in Section~\ref{sec:proof}.

\medskip
$c_0$:
{\footnotesize\ttfamily\begin{flushleft}
0011224333226100 4477156556567734 5534767617674455 6232030110402321\\
6655374774745516 2123306001034212 4300112222610033 7716545435456677\\
7766545345456177 3300162222110034 2124301006033212 6155474774735566\\
1232040110302326 5544767167674355 4377656556517744 0016223334221100
\end{flushleft}}

$c_1$:
{\footnotesize\ttfamily\begin{flushleft}
5476513217400362 0211763037254465 2475214566300317 0363764051245217\\
3306401722517654 6544252760731103 1702606345317524 1752345140763206\\
6023670415432571 4257135436062071 3011370672524456 4567152271046033\\
7125421504673630 7130036654125742 5644527303671120 2630047123156745
\end{flushleft}}

$c_3$:
{\footnotesize\ttfamily\begin{flushleft}
3750165632114207 4523152470667034 6144707205234563 6207330114572651\\
0762043156445327 4173627021056315 2315243576701160 5016574634320742\\
2470234364756105 0611076753425132 5136501207263714 7235446513402670\\
1562754110337026 3654325027074416 4307660742513254 7024112365610573
\end{flushleft}}


\begin{thebibliography}{99}
\bibitem{behague}
N.~C.~Behague, \emph{Semi-perfect $1$-factorizations of the hypercube},
Discrete Math. \textbf{342} (2019), 1696--1702. \href{https://doi.org/10.1016/j.disc.2019.01.035}{doi:10.1016/j.disc.2019.01.035}.

\bibitem{bhkl}
U.~Blass, I.~Honkala, M.~G.~Karpovsky and S.~Litsyn,
\emph{Short dominating paths and cycles in the binary hypercube},
Ann. Comb. \textbf{5} (2001), 51--59. \href{https://doi.org/10.1007/PL00001292}{doi:10.1007/PL00001292}.

\bibitem{byrnes}
K.~M.~Byrnes, \emph{A new method for constructing circuit codes},
Bull. Inst. Combin. Appl. \textbf{80} (2017), 40--60; \href{https://arxiv.org/abs/1604.02755}{arXiv:1604.02755}.

\bibitem{ck}
R.~Caha and V.~Koubek, \emph{Spanning regular caterpillars in hypercubes},
European J. Combin. \textbf{18} (1997), 249--266. \href{https://doi.org/10.1006/eujc.1996.0090}{doi:10.1006/eujc.1996.0090}.

\bibitem{dhm}
T.~Dvo\v{r}\'ak, I.~Havel and M.~Mollard,
\emph{On paths and cycles dominating hypercubes},
Discrete Math. \textbf{262} (2003), 121--129. \href{https://doi.org/10.1016/S0012-365X(02)00524-1}{doi:10.1016/S0012-365X(02)00524-1}.

\bibitem{ev}
T.~Etzion and A.~Vardy, \emph{Perfect binary codes: constructions, properties, and enumeration},
IEEE Trans. Inform. Theory \textbf{40} (1994), 754--763. \href{https://doi.org/10.1109/18.335887}{doi:10.1109/18.335887}.

\bibitem{gregor}
P.~Gregor, \emph{Hypercube $1$-factorizations from extended Hamming codes},
Electron. Notes Discrete Math. \textbf{34} (2009), 627--631. \href{https://doi.org/10.1016/j.endm.2009.07.106}{doi:10.1016/j.endm.2009.07.106}.

\bibitem{griggs}
J.~R.~Griggs, \emph{Spanning trees and domination in hypercubes},
Integers \textbf{21A} (2021), A13; \href{https://arxiv.org/abs/1905.13292}{arXiv:1905.13292}.

\bibitem{lyle1}
W.~Lyle, \emph{Exact connected domination number of $Q_{10}$ $(\gamma_c=128$, $L=896)$, new upper bounds for hypercubes and folded cubes, and verified domatic partitions},
version~1.0.1, Zenodo, December 30, 2026. \href{https://doi.org/10.5281/zenodo.25812475}{doi:10.5281/zenodo.25812475};
\url{https://github.com/waydelyle/hypercube-connected-domination-records}.

\bibitem{lyle2}
W.~Lyle, \emph{Spread-3 circuit codes in $Q_{11}..Q_{18}$ via nonlinear coset switching, strict $Q_8$ connected domination lower bound $(\gamma_c\ge43)$, $\FQ_{10}$ dominating $64$-cycle exclusion, and pure-kernel Lean~4 proofs},
version~1.0.0, Zenodo, December 30, 2026. \href{https://doi.org/10.5281/zenodo.25800671}{doi:10.5281/zenodo.25800671}.

\bibitem{oeis}
OEIS Foundation Inc., \emph{The On-Line Encyclopedia of Integer Sequences}, entry A404241, \url{https://oeis.org}, read on January 4, 2027.

\bibitem{phelps}
K.~T.~Phelps, \emph{A combinatorial construction of perfect codes},
SIAM J. Algebraic Discrete Methods \textbf{4} (1983), 398--403. \href{https://doi.org/10.1137/0604040}{doi:10.1137/0604040}.

\bibitem{singleton}
R.~C.~Singleton, \emph{Generalized snake-in-the-box codes},
IEEE Trans. Electron. Comput. \textbf{EC-15} (1966), 596--602. \href{https://doi.org/10.1109/PGEC.1966.264382}{doi:10.1109/PGEC.1966.264382}.

\bibitem{soloveva}
F.~I.~Solov'eva, \emph{On binary nongroup codes} (Russian),
Metody Diskret. Analiz. \textbf{37} (1981), 65--76.
\end{thebibliography}
\end{document}